\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks,pdfauthor={Robert Barritz},pdftitle={The sharp height-five cutoff for P-partition uniqueness}]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\newtheorem{theorem}{Theorem}[section]

\newcommand{\sh}{\operatorname{sh}}
\PaperTitle{The sharp height-five cutoff for $P$-partition uniqueness}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{10 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For naturally labeled posets of Greene shape $(5,2,2,1^k)$, the $P$-partition
generating function distinguishes all orders up to isomorphism exactly when
$k\leq4$. At $k=4$, removing the uppermost maximum antichain leaves a
six-element marked core. The shape test must exclude two disjoint chains of
lengths $5$ and $3$, or $4$ and $4$. Exhaustive enumeration and three exact
specializations separate $80{,}881{,}599$ isomorphism classes. Adding common
isolated vertices transfers the exclusion to smaller $k$. An explicit fourteen-point pair gives equality at $k=5$. Common
isolate padding gives equality at larger $k$.
\end{abstract}
\PaperAssuranceStatus{The cutoff theorem is provisional. Two implementations
agree on the thirteen-element orders of the specified shape. Both
implementations check the first weighted count for every order and each
later count for the orders still tied. They share the reduction to
a marked core. The written completeness and padding arguments still need
stronger verification before the cutoff can be treated as established.
No qualified human mathematical examination is documented.}

\section{Introduction}
For a naturally labeled finite poset $P$, write
\[
K_P(\mathbf x)=\sum_f\prod_{v\in P}x_{f(v)},
\]
where the sum runs over weakly order-preserving maps from $P$ to the positive
integers. Natural labels increase along strict comparisons, so the series
depends only on the order. Let $c_i(P)$ be the largest size of a union of
$i$ chains and set $c_0(P)=0$. The nonzero differences
$c_i(P)-c_{i-1}(P)$ form the Greene shape $\sh(P)$. Its first part is the
height and its number of parts is the width \cite{Greene,LW}.

Liu and Weselcouch show that $K_P$ determines $\sh(P)$
\cite[Corollary~3.12]{LW}. Their Theorem~5.5 constructs collisions for
shapes containing $(3,3,1)$ or $(2,2,2,2)$ and their Section~5 leaves
$(h,2,2,1^k)$ open. The companion preprint gives the construction for its candidate connected
family \cite[Theorem~1]{Seed}. The height-three and height-four preprints
report the same boundary as candidate results at those heights
\cite[Theorem~1.1]{HeightThree,HeightFour}. The new case is the exclusion
at height five and $k=4$.

\begin{theorem}\label{thm:cutoff}
For every integer $k\geq0$, among naturally labeled finite posets of Greene
shape $(5,2,2,1^k)$ there is a pair of nonisomorphic posets with equal
$P$-partition generating functions if and only if $k\geq5$.
\end{theorem}

The uppermost maximum antichain reduces the thirteen-element exclusion
to a finite search over six-element cores and attachments. The key shape
check is the two-chain obstruction in Section~\ref{sec:shape}. Section~\ref{sec:eval}
uses exact weighted counts to compare all surviving orders across cores.
Section~\ref{sec:transfer} pads a hypothetical lower-$k$ collision to
contradict the exclusion and pads the $k=5$ witness to get later collisions.

\section{The six-element marked core}\label{sec:core}
For an antichain $A$, write $\downarrow A$ for the order ideal it generates.
By \cite[Lemma~4.10]{LW}, there is a unique maximum antichain $A$ with
every other maximum antichain contained in $\downarrow A$. Call it
uppermost. At $k=4$ it has size seven. Every point of $C=P\setminus A$
is comparable with a point of $A$, since $A$ is maximal. A point of $C$
cannot lie both above and below points of $A$. Mark it lower if it
lies below a point of $A$, and upper otherwise. The lower points form
an ideal $L$ of the induced six-element core $C$.

For each $a\in A$ let $D_a\subseteq L$ be the core points below $a$ and
$U_a\subseteq C\setminus L$ those above $a$. An allowed attachment has
$D_a$ an ideal of $C$, $U_a$ a filter of $C$, and $d<u$ in $C$ for all
$d\in D_a$ and $u\in U_a$. These conditions follow by transitivity.
Conversely, they ensure transitivity in every triple involving one
attachment. A core point cannot be above one attachment and below another,
since the two directions use disjoint parts of the marking. Thus no
transitivity constraint between different attachments is missing.
Call $D_a\cup U_a$ the attachment type. The marking fixes the
direction of each incidence.

A core antichain $S$ can be extended by exactly those attachments whose
incidence sets are disjoint from $S$. Let $N(S)$ be their number, counted
with multiplicity. Width seven and uppermostness are equivalent to
\begin{equation}\label{eq:budget}
 |S|+N(S)\leq 7-\mathbf 1_{\{S\not\subseteq L\}}
 \qquad\text{for every nonempty core antichain }S.
\end{equation}
Indeed, $S$ together with all its compatible attachments is an antichain.
Its size cannot exceed seven. If $S$ contains an upper point it cannot
have size seven, because that point lies outside $\downarrow A$.
For a singleton $S$, the bound requires at least one incident attachment
at a lower point and at least two at an upper point. Thus the recovered
marks agree with their defining orientations. The inequalities then
force every maximum antichain to lie in $\downarrow A$, which makes
$A$ uppermost.

Every order isomorphism preserves the uppermost antichain, and therefore
induces a marked-core isomorphism. Conversely, a marked-core isomorphism
carrying one attachment multiset to the other extends to the whole order
by matching equal types. For each marked core we thus keep the least
sorted attachment multiset in each orbit of the mark-preserving
automorphism group. The marked inventory was checked by independently
enumerating the unmarked six-element orders and marking each of their
ideals.

\section{The two-chain shape check}\label{sec:shape}
On thirteen points, at width seven and height five, the six remaining positive parts sum to
eight. The shape is $(5,2,2,1^4)$ exactly when $c_2\leq7$. In fact, the
bound makes all six parts at most two, so exactly two are twos.

An order of height five fails this test exactly when it has disjoint
chains with lengths $5$ and $3$, or $4$ and $4$. To see this, take two
chains whose union has at least eight points. Remove their overlap from
one chain, then shorten the resulting disjoint chains to a union of
size eight. Neither chain can use more than one point of $A$. The
union must therefore use all six core points and two distinct
attachments. Both chains have at most five points, leaving just the two
stated splits. Conversely, either split gives $c_2\geq8$.

Equivalently, look for complementary core subsets that are chains
of sizes $4$ and $2$, or $3$ and $3$, and whether distinct attachments
are incident with all the points in the respective subsets. In that case
each attachment can be inserted in its chain, since it is comparable
with every core point in that chain. Distinct attachments may have the
same type. For each allowed type, calculate the greatest chain size
through its attachment. The assembled height is the maximum of the core
height and those sizes for the selected types, because every chain uses
at most one attachment. Before enumeration, discard cores and types
that force a longer chain. If the core height is below five, a retained
multiset must select at least one type whose greatest chain size is
five. A core with no such available type can be discarded.

For example, take the relations generated by
\[
1<2<3<12,\qquad 4<5<6<13,\qquad 3<6,
\]
and make $7,\ldots,11$ isolated. The maximal elements form the
uppermost maximum antichain $\{7,\ldots,13\}$, with all core points lower.
The first two displayed chains are disjoint four-chains.
The only five-chain is $1<2<3<6<13$, and its complement contains no
three-chain. A test using only the $5+3$ split would accept this order.

\section{Exact separation}\label{sec:eval}
For a positive integer palette $\mathbf w=(w_1,\ldots,w_q)$, let
$V_{\mathbf w}(P)=K_P(w_1,\ldots,w_q,0,\ldots)$.
For a fixed weak coloring of the core, each attachment may independently
take any color between the largest lower color and the smallest upper
color. The empty lower or upper condition gives the endpoint $1$ or
$q$, respectively. Multiply the sums of allowed weights for the seven
attachments by the weight of the core coloring, then sum over core
colorings. This computes $V_{\mathbf w}$.

The second implementation works with color-prefix ideals of the
assembled order. For each color of weight $w$, a prefix ideal $I$ can
extend to an ideal $J\supseteq I$, contributing the current weight
times $w^{|J\setminus I|}$. Starting at the empty ideal and ending at
the full order counts every weak coloring once. Equal consecutive
prefix ideals allow unused colors. The largest possible evaluation is
bounded by $(\sum_i w_i)^{13}$. For the palettes below the maximum
bound is $28^{13}<2^{64}$, and both compiled evaluators check integer
arithmetic.

The inventory consists of $4{,}162$ marked cores, of which $1{,}088$
survive the height prefilter. The search accounts for $746{,}524{,}320$
attachment multisets after that prefilter. Of the viable cores, 774
contribute to the final list of
$80{,}881{,}599$ isomorphism classes. The two coverage traversals agree row for row. First-palette values are compared globally, and each
later palette is evaluated on exactly the orders still tied at the
preceding stage. Partitioning the comparison by the first value keeps
equal values together. Separate readback checks this routing and
reconstructs each later input from the actual ties.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Palette & Orders evaluated & Tied pairs & Cross-core tied pairs\\
\midrule
$(1,2,4)$ & $80{,}881{,}599$ & $6{,}347{,}903$ & $3{,}384{,}459$\\
$(2,3,5,7)$ & $11{,}009{,}911$ & $813$ & $0$\\
$(2,3,5,7,11)$ & $1{,}626$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The three exact values therefore distinguish every pair in this finite
universe. If two series were equal then all three evaluations would
agree, so this proves the required exclusion at $k=4$ given the
coverage argument. Greene-shape invariance also covers a comparison
with an arbitrary naturally labeled finite poset.

\section{Transferring the boundary}\label{sec:transfer}
Adjoining a common isolated point multiplies both series by
$\sum_{i\geq1}x_i$ and appends a part of size one to both Greene shapes.
For the shape claim, the best union of $i$ chains either omits the new
point or uses one chain for that point alone. Its size is
$\max(c_i,1+c_{i-1})$. Up to the old width, $c_i-c_{i-1}\geq1$,
so the old differences are preserved. One more chain covers the isolate. Isomorphism preserves the number of isolated points
and the order induced by the nonisolated points. Common isolate padding
therefore preserves nonisomorphism. A collision at any $k<4$ would give
one at $k=4$.

At $k=5$ put a common two-element chain below the twelve-element pair in
\cite[Theorem~1 and Table~1]{Seed}. The resulting two orders have
fourteen points. The verification report links the seed data to the published table.
For explicit reproduction, give the two orders the common covers
\[
\begin{gathered}
(1,2),(2,3),(2,4),(2,11),(3,7),(3,9),(5,13),(6,14),(7,12),\\
(7,14),(8,14),(9,12),(9,13),(10,12),(10,13),(11,12),(11,13).
\end{gathered}
\]
Add the following covers to the indicated poset.
\[
\begin{array}{c@{\quad}l}
P &(2,5),(2,6),(3,8),(3,10),(4,12),(5,14),(6,13)\\
Q &(2,8),(2,10),(3,5),(3,6),(4,13),(4,14),(6,12).
\end{array}
\]
In both orders the vertices $4$ through $11$ give an eight-element
antichain. The chain $1<2<3<7<12$, two disjoint pairs ($5<13$ and
$8<14$ in $P$, $4<13$ and $8<14$ in $Q$), and five singletons give a
matching chain cover. After deleting $1,2$, every three-chain contains
vertex~$3$, and no four-chain remains. Thus the full orders have height
five, and two chains cover at most five of the remaining points.
It follows that $c_2=7$ in both orders, and the height, width and order
give the stated shape.

For nonisomorphism, delete the two unique bottom vertices in succession.
Among minimal vertices, only vertex~$3$ has a nonmaximal strict successor.
Its unique immediate successor below a single maximal vertex is $8$ in
$P$ and $5$ in $Q$. The corresponding maxima are $14$ and $13$. Two of the other
minimal vertices lie below that maximum in $P$, compared with three
in $Q$.

The support checks equality directly in both full coefficient bases.
The ordinal-sum identity also explains the connection to the seed. For a fixed color
$i$ of the upper vertex of the new bottom chain, the seed sees only
$x_i,x_{i+1},\ldots$, with a common factor $x_i\sum_{j\leq i}x_j$
from the two new vertices. The support also checks all $8{,}192$
coefficients in each of the monomial and fundamental bases. Common isolate
padding gives collisions for every $k>5$, completing the proof.

\section{Scope, further extensions, and assurance}
\subsection{Scope and further directions}
The theorem concerns the specified family at height five. The companion preprint proposes the corresponding connected existence
range at greater heights \cite{Seed}.
The corresponding exclusion at greater heights remains open here.

\subsection{Research standard, status and verification}
This work uses the author's AI Assisted Mathematical Research Public
Release Standard (AIM-R), version 2.6, editorial edition 2 \cite{AIMR}.
Theorem~\ref{thm:cutoff} is a candidate theorem. Its support consists of
the written coverage and padding arguments, the exhaustive computation,
separate implementation checks and the checked positive witness.
The local routes share the marked-core reduction, audited inventory,
viability flags and automorphism data.
The written reduction and transfers remain outside the mechanically
checked scope.

\subsection{AI assistance and actual human assessment}
Codex performed the computational development, verification and manuscript
preparation. Separate fresh Codex contexts examined the statement alone
and audited the exposition. Claude Opus 5.5 (Anthropic) provided
substantive adversarial AI review of Revision~1 and reported a separate
Linux reimplementation reproducing the finite comparison.
Robert Barritz directed the investigation and retains
responsibility for release and corrections. No qualified human mathematical
examination is documented.

\subsection{Tools and computational resources}
The calculation used Python, NetworkX and compiled C\# on Windows. Weighted
counts use exact integer arithmetic. The verification report records versions,
run limits and the separate implementations.

\subsection{Reproducibility and supporting material}
At \href{https://doi.org/10.5281/zenodo.24116959}{doi:10.5281/zenodo.24116959}, the \nolinkurl{Height_five_P_partition_cutoff_V1_support.zip}
contains the reader replay, the claim map and the Verification and
Reproducibility Report at
\begin{center}
\nolinkurl{report/Verification_and_reproducibility_report_V1.pdf}.
\end{center}
The README distinguishes the bounded witness check from the full census
replay.

\subsection{Reuse and declarations}
Original material is offered under CC0 1.0 Universal. Cited works retain
their applicable rights.

\subsection{Corrections}
Reports may be submitted at \url{https://tally.so/r/XxVr70}, identifying
the edition and statement. Released editions will be preserved and
substantive corrections linked to the affected version.

\end{document}